\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm,top=27mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Luke},pdftitle={Torelli up to isogeny for quartic double solids}]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\cP}{\mathcal P}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Gr}{Gr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\vspace{-2em}\Large\bfseries Torelli up to isogeny for quartic double solids}
\author{Luke}
\date{}
\begin{document}
\maketitle
\vspace{-1.7em}
\begin{abstract}
Let $X$ be a very general smooth complex quartic double solid. We prove that every smooth quartic double solid $Y$ whose intermediate Jacobian is isogenous to that of $X$ is isomorphic to $X$. In particular, stable birationality to $X$ determines the isomorphism class within this family. We deduce uniqueness from Voisin's finiteness theorem by showing that the monodromy groups at all the isogenous periods preserve a common lattice. An affine pencil gives irreducibility modulo every prime. We also give a direct proof of the requisite finiteness using the infinitesimal variation of Hodge structure.
\end{abstract}

\section{The isogeny problem}

A smooth quartic double solid is a double cover of $\PP^3$ branched along a smooth quartic surface. We work over $\C$ and write $J(X)$ for its principally polarized intermediate Jacobian. Very general means outside a countable union of proper closed algebraic subsets.

\begin{theorem}\label{main}
Let $X$ be a very general smooth quartic double solid and $Y$ any smooth quartic double solid. The following conditions are equivalent:
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item $X$ and $Y$ are isomorphic.
\item $X$ and $Y$ are stably birational.
\item $J(X)$ and $J(Y)$ are isogenous as abelian varieties.
\end{enumerate}
\end{theorem}

Debarre's Torelli theorem \cite[Thm.~9.2]{D} recovers $X$ from the polarized isomorphism class of $J(X)$. Voisin \cite[Thm.~4.1(c)]{V} proves that condition (3) leaves only finitely many possibilities for $Y$ up to isomorphism. Our task is to recover the integral polarized period from that finite set.

The distinction between a finite orbit and a fixed lattice matters here. For example, $\mathrm{SL}_2(\Z)$ permutes the index-$p$ sublattices of $\Z^2$, whose homothety classes are distinct. The key is to make the full monodromy at \emph{each} partner act on the same finite set of classes. A common invariant lattice then forces all those classes to coincide.

Section~\ref{lattices} proves the general assertion. Section~\ref{pencil} verifies its hypotheses and proves the theorem. Appendix~\ref{alternative} gives another proof of the finiteness input, following Voisin's reduction to infinitesimal period data.

\section{A finite set of isogenous periods}\label{lattices}

Let $S$ be a smooth irreducible complex quasi-projective variety carrying a principally polarized integral variation of Hodge structure of types $(1,0),(0,1)$. Write $A_s$ for the corresponding abelian variety, $L_s=H_1(A_s,\Z)$ for its lattice and $\psi_s$ for the alternating form. Put
\[
 j:S\longrightarrow\mathcal A_g,\qquad Z_0=j(S),\qquad Z=\overline{Z_0},
 \qquad \cP_s=\{[B]\in Z_0:B\text{ is isogenous to }A_s\}.
\]
Here $\mathcal A_g$ is the coarse moduli space of principally polarized abelian varieties of dimension $g$, and brackets denote polarized isomorphism classes.

\begin{lemma}\label{finite}
Suppose that for very general $s$ the algebra $\End^0(A_s)=\End(A_s)\otimes\Q$ equals $\Q$ and $\cP_s$ is finite. Suppose also that monodromy on $L_s/pL_s$ is irreducible for every prime $p$. Then $\cP_s=\{j(s)\}$ for very general $s$.
\end{lemma}

\begin{proof}
We first establish two facts about realization of quotients which do not require finiteness of $\cP_s$.

\smallskip\noindent\emph{Realization on monodromy orbits.}
Suppress the base point in $L$ and $\psi$. For $m\ge1$ form the finite cover $E_m\to S$ of lattices
\[
 L\subseteq M\subseteq m^{-1}L,\qquad
 m\psi\text{ integral and unimodular on }M.
\]
With the given complex structure, $M$ defines a principally polarized quotient of multiplier $m$. Conversely, for an isogeny pulling the target form back to $m\psi$, pull back the target lattice to $M$. Then $m\psi(M,L)\subseteq\Z$, giving the upper inclusion by unimodularity. All subgroups satisfying the form condition are allowed, even when $M/L$ is not free over $\Z/m\Z$.

These are locally constant choices in a finite group, so the cover is finite \'etale by Riemann existence. The quotient period map $j_m:E_m\to\mathcal A_g$ is algebraic. Indeed, $M$ is an integral local system on the cover with unchanged complex Hodge filtration. For both $j_m$ and $j$, add full symplectic level at least three on a finite \'etale cover, apply Borel algebraicity \cite[Thm.~3.14]{M} and descend to the coarse space.

By Chevalley's theorem $Z_0$ is constructible. On each connected component of $E_m$, which is smooth and irreducible, membership in $j_m^{-1}(Z_0)$ is constant on a dense open. The images of the closed complements under the finite projection are proper closed subsets. Removing them gives a dense open $S_m\subseteq S$. For $s\in S_m$, the realized choices form a union of full monodromy orbits, since these are the intersections of the fibre with the connected components of the original cover.

\smallskip\noindent\emph{Representatives at all partners.}
For any isogeny $u:A\to B$ between principally polarized abelian varieties with $\End^0(A)=\Q$, the endomorphism $\lambda_A^{-1}u^\vee\lambda_B u$ is scalar. It preserves the integral lattice and positivity forces its scalar to be a positive integer. The same endomorphism algebra occurs throughout the isogeny class by rational conjugation.

The relation $T_a$ of periods joined by an isogeny of multiplier $a$ is constructible with finite fibres in both directions. Apply the preceding construction over a fine moduli space and forget level. For the reverse direction use the polarized adjoint, also of multiplier $a$. For any dense open $U\subseteq Z$ we obtain
\[
 \dim\overline{\operatorname{pr}_1(T_a\cap (Z\times(Z\setminus U)))}
 \leq \dim(Z\setminus U)<\dim Z.
\]
Thus all partners of a very general source belong to every member of any prescribed countable collection of dense opens of $Z$. Indeed, exclude the inverse images of these closures for all $a$ and all the specified opens.

For each $D\ge1$ prescribe a dense open $U_D$ contained in $j(\bigcap_{m\le D}S_m)$, which exists by constructibility and dominance. Now fix a very general source satisfying all the exclusions. By finiteness we may choose one isogeny for each ordered pair of partners and bound their multipliers by a single $D$. Since all partners lie in $U_D$, each has a representative $s_i$ in $\bigcap_{m\le D}S_m$. Transport the chosen maps to these representatives by polarized isomorphisms.

\smallskip\noindent\emph{A common lattice.}
Write $L_i=L_{s_i}$, $V_i=L_i\otimes\Q$ and let $\Gamma_i$ be the full monodromy at $s_i$. Choose rational Hodge identifications $b_i:V_i\to V=H_1(A_s,\Q)$ induced by quasi-isogenies. They are unique up to rational scalars. Consider the finite set of rational homothety classes
\[
 \mathcal L=\{[b_i L_i]\}_i.
\]
For the chosen isogeny $u_{ij}$ the lattice $u_{ij}^{-1}L_j$ represents a point of $(E_m)_{s_i}$ with $m\le D$. Its image under $b_i$ has class $[b_jL_j]$, since $b_i u_{ij}^{-1}b_j^{-1}$ is scalar. For every $\gamma\in\Gamma_i$ the lattice $\gamma u_{ij}^{-1}L_j$ is still realized by the first step. Its quotient belongs to $\cP_s$. Identifying this quotient with its representative gives the same scalar comparison. Thus $b_i\Gamma_i b_i^{-1}$ permutes $\mathcal L$.

Let $G$ be generated by all these groups. The orbit of one actual lattice $b_1L_1$ is finite, since its classes lie in $\mathcal L$ and determinant one fixes covolume. Two rationally homothetic lattices of equal covolume coincide. The sum $N$ of this orbit is a full $G$-invariant lattice.

Fix $i$ and a prime $p$. Multiply $N\otimes\Z_p$ by a power of $p$ to place it inside $b_iL_i\otimes\Z_p$ with nonzero image modulo $p$. This image is invariant under $b_i\Gamma_i b_i^{-1}$ and hence surjective by irreducibility. Nakayama's lemma gives equality. The exponents vanish at almost all primes, so their product of prime powers scales $N$ to $b_iL_i$ over $\Z$. Consequently a rational Hodge identification between any two partners scales to an integral isomorphism. Its positive multiplier $\mu$ satisfies $\mu^{2g}=1$ by unimodularity. It is therefore a polarized isomorphism.
\end{proof}

\section{The quartic pencil}\label{pencil}

Take $S$ to be the open subset of the affine space of quartic forms in four variables defining smooth surfaces. The family $z^2=f$ with $z$ of weight two has a polarized variation $H^3(1)$ giving the intermediate Jacobians. By duality we can compute monodromy on the free middle homology lattice $L$, of rank 20, with its unimodular intersection pairing.

\begin{proposition}\label{mono}
The monodromy on $L/pL$ is irreducible for every prime $p$. At a very general point the rational endomorphism algebra of the intermediate Jacobian is $\Q$.
\end{proposition}

\begin{proof}
Consider the family $\mathcal D\to\A^1$ defined by
\[
 z^2=\sum_{i=1}^3(x_i^4-a_i x_i x_0^3)+t x_0^4,
 \qquad a_i=4r_i^3,\qquad (r_1^4,r_2^4,r_3^4)=(1,3,9).
\]
It is proper since $\mathcal D$ is finite over $\PP^3\times\A^1$. The fixed branch section at $x_0=0$ is smooth. On $x_0=1$ solving for $t$ identifies the total space of this chart with $\C^4$. The critical points have $z=0$ and $x_i=r_i\zeta_i$ with $\zeta_i^3=1$. The Hessian of $t$ has diagonal entries $2,-12x_1^2,-12x_2^2,-12x_3^2$. The 27 values $3\sum_i r_i^4\zeta_i$ are distinct: in any difference the largest differing weight dominates the others, as all nonzero differences of cube roots of unity have modulus $\sqrt3$. Each critical fibre has a single node with transverse smoothing parameter $t$.

The divisor complementary to the chart is $B\times\A^1$, where $B$ is the double plane branched over the Fermat quartic. It is a blowup of the plane at seven points \cite[\S6.3.3]{Do}, so $H_1(B,\Z)=0$. Excision and the Thom isomorphism for the complex normal line give
\[
 H_3(\mathcal D,\C^4;\Z)\simeq H_1(B\times\C,\Z)=0,
 \qquad H_3(\mathcal D,\Z)=0.
\]
For a regular fibre $F$, the relative group $H_4(\mathcal D,F;\Z)$ is generated by the 27 Lefschetz thimbles. Indeed, take a closed disc containing all critical values in its interior. The exterior retracts to the boundary by lifting radial contraction under the proper submersion. Inside the disc use distinguished paths from the base point to small disjoint discs about the critical values. The bundle over the tree of paths retracts onto $F$. Excision reduces the relative calculation to one complex Morse pair per disc, each contributing a single integral generator in degree four. This is the disc calculation of \cite[Thm.~10 and Cor.~3]{Mo}. Equivalently, for its compact formulation one can compactify over $\PP^1$ and resolve over infinity, leaving the proper family over $\A^1$ unchanged. The boundary map
\[
 H_4(\mathcal D,F;\Z)\longrightarrow H_3(F,\Z)
\]
is surjective by the preceding vanishing. Thus the vanishing cycles span $L$ integrally.

The quartic discriminant is irreducible: incidence with a singular point is a vector bundle over $\PP^3$ since the four gradient conditions are independent. Its open stratum of forms with just one ordinary node is connected. Positive meridians about this stratum are conjugate and generate the complement group when all paths to the base point are allowed. Indeed, fill a loop in affine space by a disc transverse to that stratum and missing its complement in the discriminant, of complex codimension at least two in affine space.

By Picard--Lefschetz the meridians act by transvections
$T_\delta(v)=v\pm\langle v,\delta\rangle\delta$.
Given a nonzero vector in an invariant subspace modulo $p$, unimodularity and spanning give a pencil cycle pairing nontrivially with it. Subtracting the vector from its transform puts the image line of $T_\delta-1$ in the subspace. By conjugacy this holds for every meridian, so the subspace is all of $L/pL$, including for $p=2$.

Finally apply Cattani--Deligne--Kaplan \cite[Thm.~1.1]{CDK} to the weight-zero endomorphism variation. For each integral norm bound the space of integral Hodge classes with that bound is finite over $S$. Exclude the images of nondominating components for all bounds. After clearing denominators, any Hodge endomorphism at a remaining point stays Hodge on the universal cover. Indeed, locally the class labels a flat branch whose Hodge locus has full dimension by dominance and finiteness. Its Hodge equations therefore continue identically. The monodromy orbit in the fibre is finite by the fixed norm bound. Thus the endomorphism commutes with a positive power of each transvection, hence with the transvection itself since $(T_\delta-1)^2=0$ and we work over $\Q$. It preserves every vanishing line. Generation and conjugacy give a common eigenvalue on these spanning lines, proving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The first implication is immediate and the second is \cite[Cor.~3.6(a)]{V}. By \cite[Thm.~4.1(c)]{V} only finitely many isomorphism classes of smooth quartic double solids satisfy (3). Hence the realized polarized periods in the isogeny class are finite. Proposition~\ref{mono} and Lemma~\ref{finite} give a polarized isomorphism. Debarre \cite[Thm.~9.2]{D} now gives a projective isomorphism, with genericity required only of $X$.

The map from equations to moduli of smooth branch quartics has irreducible fibres, the orbits under changes of coordinates and scaling. For each exceptional proper closed subset of $S$, its complement has constructible image containing a dense open in moduli. Over the intersection of these countably many opens, the complements restrict to dense opens in the same irreducible fibre. They meet over $\C$, and the assertion is independent of the chosen equation.
\end{proof}

\clearpage
\appendix
\section{Finiteness by a tangent calculation}\label{alternative}

We give an alternative proof of the finiteness used above. Following \cite[\S4, (25)--(26) and Prop.~4.4]{V}, we compare the kernels of multiplication of quadrics. We compute the dimension of the fibres with the change of basis included, so that the argument counts all smooth competitors.

Put $P=\C[x_0,\ldots,x_3]$, $V=P_2$, $J(f)=(\partial_i f)$, $R=P/J(f)$ and $J_k(f)=J(f)\cap P_k$. The weighted equation $z^2-f$ has weight sum six and its Jacobian ring is $R$, since differentiation kills $z$. The period differential is given by multiplication $R_4\otimes R_2\to R_6$, with $H^{2,1}=R_2=V$ and all of $R_4$ supplied by varying $f$ \cite[Lemmas 5.4--5.5]{LRZ}. The four cubics form a regular sequence by smoothness. Hence $J_4(f)$ has dimension 16, $R_4$ has dimension 19 and the socle has degree eight. By the perfect pairing on $R_4$ and surjectivity of $\Sym^2 V\to R_4$, the marked period differential has rank 19. Its image in $\Sym^2 V^*$ has annihilator
\[
 K_f=\ker(\Sym^2 V\xrightarrow{m} P_4\to R_4),\qquad \dim K_f=36.
\]

Take a very general source in all the opens $S_m$ of Lemma~\ref{finite}. The argument with $T_a$ there, before invoking finiteness, puts every realized isogenous target in the smooth locus of the 19-dimensional $Z$. Both periods have only $\pm1$ as polarized automorphisms by Proposition~\ref{mono} and isogeny invariance of the rational endomorphism algebra. These automorphisms act trivially on Siegel space. Locally the quotient on the chosen sheet of $E_m$ acts on marked periods by a fixed rational symplectic similitude, and its image lies in $Z_0$ by the construction of $S_m$. The similitude is a local biholomorphism and thus identifies the two tangent spaces of $Z$ by equality of dimensions. At any equation for the target the differential also fills that tangent space. Since the induced map on symmetric forms is a change of basis up to scalar, $K_{f'}$ lies in the $\GL(V)$-orbit of $K_f$.

Consider
\[
 \Phi:S\times\GL(V)\to\Gr(36,\Sym^2 V),\qquad
 (f,B)\longmapsto(\Sym^2 B)K_f.
\]
The group $\GL(P_1)\times\C^\times$ acts in the fibres by
$(h,c)\cdot(f,B)=(hf,cB(\Sym^2 h)^{-1})$.
Its orbits have dimension 17. Indeed the sixteen $x_i\partial_j f$ are independent, so the stabilizer of $f$ in $\GL(P_1)$ is finite, and then $c$ is determined.

Let $(u,A)\in P_4\oplus\End V$ belong to $\ker d\Phi_{(f,1)}$. The fixed space $I=\ker m$ lies in every $K_f$, so
\[
 m(A^{(2)}I)\subseteq J_4(f),\qquad
 A^{(2)}(v\odot w)=Av\odot w+v\odot Aw.
\]
For general $f$ the solutions $A$ to this condition are precisely the linear derivations induced from $P_1$. These always solve it, so by openness of maximal rank it suffices to check the Fermat form, where $R=P/(x_i^3)$.

Apply the condition to $x_i^2\odot x_j^2-(x_i x_j)\odot(x_i x_j)$. For a term of $A(x_i^2)$ missing $x_i$, choose $j$ different from $i$ and outside its support. Its product with $x_j^2$ survives in $R$ and cannot cancel since the other summands contain $x_i$. Thus $x_i$ divides $A(x_i^2)$. Subtract the derivation sending each $x_i$ to $A(x_i^2)/(2x_i)$. Now $A(x_i^2)=0$ and the same relation gives $x_i x_j A(x_i x_j)=0$ in $R$. Hence only $x_i^2,x_j^2$ can occur in $A(x_i x_j)$. For distinct $i,j,k$ use
\[
 x_i^2 A(x_j x_k)=x_i x_k A(x_i x_j)+x_i x_j A(x_i x_k)\quad\text{in }R.
\]
Neither $x_i^2x_j^2$ nor $x_i^2x_k^2$ occurs on the right, killing both remaining coefficients on the left.

Returning to general $f$, subtract a tangent to the group orbit to reduce to $(u,0)$. Stationarity of $K_f=m^{-1}(J_4(f))$ gives $x_i\partial_j u\in J_4(f)$ for all $i,j$. Each $\partial_j u$ thus represents a socle element of degree three, hence zero. Write $\nabla u=C\nabla f$ for a constant matrix $C$. Then $C\,\mathrm{Hess}(f)$ is symmetric. For general $f$ the coefficient matrices of the Hessian span all symmetric matrices: for $\sum_i x_i^4+x_0x_1x_2x_3$ the squares yield the diagonal units and the mixed terms give the complementary off-diagonal pairs. This open condition meets the previous one by irreducibility. Testing against the diagonal units and then the symmetric off-diagonal units forces $C$ scalar. Thus $u$ is a multiple of $f$.

The kernel has dimension at most $16+1=17$, with equality by the group action. The generic rank is therefore $135-17=118$. In characteristic zero the image has dimension 118 and the general fibre has dimension 17. Equivariance makes the dimension of the fibre at $\Phi(f,B)$ independent of $B$, so the fibre at $K_f$ has dimension 17 for general $f$. Each orbit in it is irreducible and locally closed of dimension 17, hence open dense in an irreducible component. Two disjoint orbits cannot be dense open in the same component. Finiteness of the components therefore gives finitely many coordinate classes of smooth equations, as required.

\begingroup\raggedright

\endgroup
\end{document}